\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{booktabs,tikz}
\definecolor{ink}{HTML}{075D65}
\definecolor{rust}{HTML}{A84819}
\usepackage[colorlinks,allcolors=ink,pdftitle={A missing triangle in polytope reconstruction}]{hyperref}
\hypersetup{pdfauthor={Fabien Stepho},
  pdfsubject={Convex polytopes, edge lengths and face lattices},
  pdfkeywords={polytope reconstruction, rigidity, combinatorial type, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\head}[1]{\par\medskip\phantomsection\noindent\textbf{#1.}\enspace}
\begin{document}
\vspace*{-24pt}
{\centering
  {\LARGE A missing triangle in polytope reconstruction\par}
  \vspace{5pt}
  {\large Fabien Stepho}\enspace\textperiodcentered\enspace
  Independent researcher, France\par
  {\small\href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}
    \enspace\textperiodcentered\enspace 31 December 2026
    \enspace\textperiodcentered\enspace
    \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}}
\begin{abstract}
Winter conjectured that a convex polytope with the origin in its interior
is determined up to an orthogonal transformation by its edge graph,
edge lengths and the distances of its vertices from the origin.
We disprove this by constructing two nonisometric $5$-polytopes on nine
vertices. The unique length-preserving isomorphism of their edge graphs
also preserves distances from the origin. Three common vertices span a triangle
whose sides are edges of both polytopes but which is a face of only one.
The polytopes are nevertheless linearly equivalent. We add a tenth vertex
to each so that the graph isomorphism still preserves all measurements,
yet the face lattices are no longer isomorphic. Thus the graph and edge lengths do not
determine the combinatorial type, answering a question of Winter.
Both constructions extend to every dimension above five.
\end{abstract}

\section{Introduction}

Let a convex polytope contain the origin in its interior. Call the distance
of a vertex from the origin its \emph{radius}. Winter conjectured that the
edge graph, edge lengths and radii determine the polytope up to an
orthogonal transformation \cite[Conjecture~1.1]{W}. He proved this when
the \emph{same} vertex correspondence also identifies the faces
\cite[\S1.1, Theorem~4.7 and Corollary~4.10]{W}.

\begin{theorem}\label{thm:nine}
There exist two nonisometric convex $5$-polytopes $P$ and $Q$, each
with nine vertices, $30$ edges and the origin in its interior, whose
edge graphs admit an isomorphism preserving edge lengths and distances
from the origin. It is the only graph isomorphism preserving edge lengths
and fixes the six vertices common to $P$ and $Q$. Three of these span
a triangle whose sides are edges of both polytopes but which is a face
of $P$ and not of $Q$. The polytopes are linearly equivalent.
\end{theorem}

\head{Three crossings}
Fix the four side lengths of a convex quadrilateral. Its diagonals can
still change. Before proving Theorem~\ref{thm:nine}, we sketch how three
such changes interact. Label the vertices of each polytope $a_i,b_i,m_i$
with indices modulo three. Only the positions of the $m_i$ differ.

\begin{figure}[h]
  \centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
                    every node/.style={inner sep=3pt}]
  \foreach \i/\j in {0/1,1/2,2/0}{
    \begin{scope}[xshift=\i*4.25cm]
      \coordinate (left) at (0,0);
      \coordinate (right) at (4.25,0);
      \coordinate (b) at (.58,1.52);
      \coordinate (a) at (3.40,1.97);
      \draw[fill=ink!4,line width=.85pt] (left)--(b)--(a)--(right)--cycle;
      \draw[ink,line width=1.15pt,dash pattern=on 4pt off 2.4pt] (left)--(a);
      \draw[rust,line width=1.35pt,dash pattern=on .9pt off 2.35pt] (right)--(b);
      \fill[ink] (a) circle (2.5pt) node[above] {$a_{\i}$};
      \fill[rust] (b) circle (2.5pt) node[above] {$b_{\j}$};
      \fill (left) circle (2.2pt) node[below=2pt] {$m_{\i}$};
    \end{scope}
  }
  \draw[line width=2.1pt] (7.65,1.97)--(8.5,0)--(9.08,1.52);
  \fill[ink] (7.65,1.97) circle (2.5pt);
  \fill[rust] (9.08,1.52) circle (2.5pt);
  \fill (12.75,0) circle (2.2pt) node[below=2pt] {$m_0$};
\end{tikzpicture}
\space
  \caption{Three quadrilateral faces, drawn schematically with $m_0$ repeated.
    The six diagonals are the only non-edges. From $P$ to $Q$ the dashed
    ones shorten and the dotted ones lengthen. The bold path $a_1m_2b_0$
    illustrates Lemma~\ref{lem:facets}.}
  \label{fig:crossings}
\end{figure}

Section~\ref{sec:nine} realizes the following three crossings in each
polytope. Dividing either side by $12$ gives the intersection of the
diagonals of $m_i b_{i+1} a_i m_{i+1}$.
\begin{equation}\label{eq:cross}
\begin{aligned}
 P\qquad 2m_i+10a_i &= m_{i+1}+11b_{i+1},\\
 Q\qquad m_i+11a_i &= 2m_{i+1}+10b_{i+1}.
\end{aligned}
\end{equation}
To expose $a_0a_1a_2$, seek an affine function $f$ vanishing there
and positive at all other vertices. Set $x_i=f(m_i)>0$. Since
$f(b_{i+1})>0$, the crossings give
\[
  x_0>\lambda x_1,\qquad x_1>\lambda x_2,\qquad x_2>\lambda x_0,
  \qquad
  \lambda=\tfrac12\ \text{in }P,\quad \lambda=2\ \text{in }Q.
\]
Exposing a side of the triangle imposes two inequalities. The triangle requires all three.
Multiplying gives $1>\lambda^3$, impossible in $Q$. We show below how
$b_0b_1b_2$ replaces $a_0a_1a_2$.

Winter also asked whether the graph and edge lengths determine the
combinatorial type \cite[Question~5.7]{W}. In Theorem~\ref{thm:nine}
the unique length-preserving graph isomorphism fails to preserve faces.
The linear equivalence induces a different bijection that preserves
faces but changes some edge lengths. After we add a tenth vertex,
no bijection of the vertices preserves faces.

\begin{theorem}\label{thm:ten}
There exist two convex $5$-polytopes, each with ten vertices, $39$ edges
and the origin in its interior, whose edge graphs admit an isomorphism
preserving edge lengths and distances from the origin. Their face lattices
are not isomorphic.
\end{theorem}

Theorem~\ref{thm:ten} by itself disproves the conjecture. In each
polytope four triangles through the new vertex are missing. Their
arrangement distinguishes the two face lattices (Figure~\ref{fig:missing}).

Winter's conjecture holds for two polytopes of dimension at most
three \cite[\S4.4]{W} and for two simple polytopes. Indeed, Blind and
Mani-Levitska \cite{BM} proved that every graph isomorphism between simple
polytopes extends to their face lattices. Kalai gave a short proof \cite{K}.
Our constructions do not address dimension four.
For the scope of the accompanying Lean~4 proofs, see
page~\pageref{sec:verification}.

Winter also proved uniqueness for origin-symmetric polytopes when the
correspondence respects antipodal pairs, and for sufficiently small
perturbations in the same dimension \cite[Theorems~4.4 and~4.5]{W}.

\section{Nine vertices}\label{sec:nine}

Work in $\R^3\times\R^2$. The first factor confines the changes in
distance to the six diagonals. In the second, take any scalene triangle
$z_0z_1z_2$ with centroid zero, for instance $z_0=(1,0)$, $z_1=(0,2)$,
$z_2=(-1,-2)$. Its unequal sides will let us recover the labels.
With $R(x,y,z)=(z,x,y)$, let $P$ and $Q$ be the convex hulls of
the following points.
\begin{equation}\label{eq:points}
\begin{array}{c@{\qquad}cc@{\qquad}c}
\toprule
 & \multicolumn{2}{c}{\text{First three coordinates}} & \text{Last two}\\
 & P & Q & P\text{ and }Q\\
\midrule
 a_i & R^i(5,-2,-2) & R^i(5,-2,-2) & 3z_i+4z_{i+1}\\
 b_i & -R^i(5,-2,-2) & -R^i(5,-2,-2) & 3z_i+4z_{i-1}\\
 m_i & R^i(-9,-22,10) & R^i(9,-10,22) & 7z_i\\
\bottomrule
\end{array}
\end{equation}
To derive the first three coordinates, take $v_i=R^i(x,y,y)$ for $a_i$
and $-v_i$ for $b_i$, with $x+2y=1$. Put $u=v_0+v_1+v_2=(1,1,1)$.
Summing \eqref{eq:cross} over $i=0,1,2$ with weights $(4,2,1)$ in $P$
and $(1,2,4)$ in $Q$ eliminates $m_1,m_2$. The $\R^3$-component of $m_0$ is
\[
 \tfrac{16}{7}(v_2-v_1)\ \pm\ \tfrac{3}{7}(v_0+16u)
 \qquad(-\text{ in }P,\quad +\text{ in }Q).
\]
To preserve the radius of $m_0$ and its distances to $a_1,b_1,a_2,b_2$,
we want the plane spanned by $v_1,v_2$ to bisect the segment between
these positions at right angles. It already contains the midpoint.
Since $u\cdot v_i=1$, perpendicularity requires
$v_0\cdot v_1=v_0\cdot v_2=2xy+y^2=-16$.
Thus $(x-y)^2=(x+2y)^2-3(2xy+y^2)=49$. Taking $x-y=7$ gives
$(x,y)=(5,-2)$. In the second factor, prescribing $7z_i$ for $m_i$ in
both lists determines the entries for $a_i$ and $b_{i+1}$.

Since $\sum z_i=0$, the midpoints $c_i=(0,z_i)$ of $a_i b_i$ span
$\{0\}\times\R^2$ affinely. The vectors $(a_i-b_i)/2$ project to
the columns of $7I-2J$, where $J$ is the all-ones matrix. The eigenvalues
$1,7,7$ of $7I-2J$ give three independent directions modulo the plane of the
midpoints. Hence the six common points span a $5$-simplex with centroid
zero, so the origin is interior to both hulls.

\head{From crossings to faces}\label{par:edges}
Substitution verifies \eqref{eq:cross}. The values $A_i,B_i,x_i$ of an
affine function at $a_i,b_i,m_i$ satisfy the same relations. Since the
nine points affinely span $\R^5$, these value vectors form a six-dimensional
space. The three relations are independent, as each involves a different
$a_i$, so their solution space also has dimension $9-3=6$. Thus every
solution comes from an affine function. Dividing by the coefficient of $m_i$ gives
\begin{equation}\label{eq:values}
 x_i+\alpha A_i=\lambda x_{i+1}+\beta B_{i+1},\qquad
 (\lambda,\alpha,\beta)=
 \begin{cases}
 (1/2,5,11/2)&\text{in }P,\\
 (2,11,10)&\text{in }Q.
 \end{cases}
\end{equation}
We use the facets to find the edges and later to add a vertex.
Let $f$ be affine and nonnegative on the list. Its \emph{support}
consists of the listed points where $f>0$. For such functions the
support of a sum is the union of the supports. The convex hull of the
zeros of $f$ on the list is a face. Every face arises this way, so
the facets correspond to minimal nonempty supports.

\begin{lemma}[The twelve facets]\label{lem:facets}
Write $M=\{m_0,m_1,m_2\}$. In each polytope, nine facets correspond
to the paths
\[
 a_i,\ m_{i+1},\ \ldots,\ m_{i+k},\ b_{i+k+1}
 \qquad(i\bmod 3,\quad k=0,1,2)
\]
in Figure~\ref{fig:crossings}. Each omits precisely the labels on its path.
The other three facets omit
$M\cup\{b_j\}$ in $P$ and $M\cup\{a_j\}$ in $Q$, one for each $j$.
\end{lemma}

\begin{proof}\phantomsection\label{par:paths}
In the figure, identify the two copies of $m_0$. From $a_i$ we can go
directly to $b_{i+1}$ or follow the bottom row to the right before going
up to a $b$. Each path in the lemma gives a support. Set
\[
 \alpha A_i=1,\qquad x_{i+j}=\lambda^{-j}\quad(1\le j\le k),
 \qquad \beta B_{i+k+1}=\lambda^{-k}
\]
and all other values to zero. Each step balances two terms on opposite
sides of one crossing equation. For instance, the bold path $a_1m_2b_0$
gives $\alpha A_1=\lambda x_2$ and $x_2=\beta B_0$.

Conversely, suppose a support contains $a_i$ and at least one $b$.
Look for the first $b$ in the order $b_{i+1},b_{i+2},b_i$.
If $B_{i+1}=0$, then \eqref{eq:values} forces $x_{i+1}>0$.
If also $B_{i+2}=0$, it forces $x_{i+2}>0$. Thus the support
contains one of the nine paths.

With no $a$ in a nonempty support we have $x_i\ge\lambda x_{i+1}$
for all $i$. All three $x_i$ must be positive, since one zero would
force every value to vanish. Hence $\lambda^3\le1$, possible only
in $P$, and some $B_j$ is positive since $\lambda^3\ne1$.
With no $b$ the inequalities reverse, giving all of $M$ and at
least one $a$ in $Q$. To obtain precisely these supports, set
\[
 (x_i,x_{i+1},x_{i+2})=(1,\lambda^2,\lambda).
\]
Two equations balance already. The remaining one reads
$\beta B_{i+1}-\alpha A_i=1-\lambda^3$. We need only $B_{i+1}$
in $P$ and only $A_i$ in $Q$, setting the other $A$'s and $B$'s to zero.
Every nonempty support therefore contains one of the twelve listed
sets, and none of them strictly contains another.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nine}]
\phantomsection\label{par:triangle}Consider the triangles
$T_a=a_0a_1a_2$ and $T_b=b_0b_1b_2$. The three exceptional facets are
$4$-simplices, each containing just five listed points. In $P$ they join
$T_a$ to the three sides of $T_b$. In $Q$ they join $T_b$ to the three
sides of $T_a$. The three facets intersect in $T_a$ in $P$ and in $T_b$
in $Q$. Since every path in Lemma~\ref{lem:facets} meets both
triangles, none of the other nine facets contains either one.
Thus $T_a$ is a face of $P$ but not of $Q$, and conversely for $T_b$.
On these six labels the exchange has the form of a bistellar flip
$T_a * \partial T_b \longleftrightarrow \partial T_a * T_b$.

In each polytope the three exceptional facets give all $15$ edges
among the six common vertices. The facet complementary to a path with
$k=2$ is a simplex on $m_i$ and the four points $a_j,b_j$ with $j\ne i$.
These three simplices give $12$ edges from $M$ to the common vertices.
The three paths with $k=0$ cover exactly
the six common vertices, so adding their functions exposes the
triangle on $M$. This gives all nine vertices and $15+12+3=30$ edges.
The six remaining pairs $m_i a_i,m_i b_i$ are diagonals. A function
exposing one would be both zero and positive at the crossing.

The quadrilaterals in Figure~\ref{fig:crossings} are indeed faces.
The paths $a_{i+1}b_{i+2}$, $a_{i+2}b_i$ and $a_{i+1}m_{i+2}b_i$
cover exactly the complement of the $i$th quadrilateral.
Its four vertices are coplanar by \eqref{eq:cross}.

One can see the missing triangle directly in $Q$. Summing the three
crossing equations gives $11\bar a=10\bar b+\bar m$, where the bars
denote centroids. Thus the centroid of $a_0a_1a_2$ lies in the convex
hull of the other six vertices, which is impossible for a face.

\head{Lengths and radii}\label{par:lengths}
In $\R^3$ the two positions of $m_0$ are reflections of each other
across the plane spanned by $v_1,v_2$. Thus $m_0$ keeps its radius and
its distances to $a_1,b_1,a_2,b_2$. Its displacement $6(3,2,2)$ in this
factor has inner products $42$ and $-42$ with $v_0$ and $-v_0$, so the squared diagonal
lengths change by $-84$ and $84$, respectively. The same holds cyclically.
Finally the inner product of distinct cyclic shifts of $(x,y,z)$ is
$xy+yz+zx$, unchanged by negating and permuting the triple. Thus the
distances within $M$ also agree.

\newpage
\head{Recovering the labels}\label{par:midpoints}
Forget the radii. The $m_i$ are the only vertices of degree six. Each
has just two non-neighbours, $a_i$ and $b_i$. These pairs partition
the six vertices of a clique spanning a $5$-simplex. All their mutual
distances are edge lengths, so the restriction of any length-preserving graph
isomorphism to this clique extends to an isometry of $\R^5$.

The isometry permutes the midpoints $c_i$. Their triangle is scalene,
so the isometry fixes each midpoint and hence their plane pointwise.
The projections of $a_i$ and $b_i$ onto it differ by $4(z_{i+1}-z_{i-1})$
in the last two coordinates, so the isometry cannot reverse a pair.
Thus the graph isomorphism fixes the six common vertices and sends each
$m_i$ of $P$ to the $m_i$ of $Q$ with the same two non-neighbours.

A bijective isometry between the polytopes would be affine by midpoint
preservation and continuity. It would induce this same graph
isomorphism and preserve the face $a_0a_1a_2$, a contradiction.

\head{Two correspondences}\label{par:labels}
Let $S$ be the linear map fixing $z_0$ and interchanging $z_1,z_2$.
The linear involution $(x,y,z,w)\mapsto(-x,-z,-y,Sw)$, $w\in\R^2$,
takes $a_i,b_i,m_i$ of $P$ to $b_{-i},a_{-i},m_{-i}$ of $Q$ by
\eqref{eq:points}. Thus $P$ and $Q$ are linearly equivalent, with
the face $a_0a_1a_2$ of $P$ mapping to $b_0b_1b_2$ of $Q$.
Had the auxiliary triangle been isosceles with apex $z_0$, $S$ would
be a reflection and this very map an isometry.
\end{proof}

\section{One more vertex}\label{sec:ten}

\begin{proof}[Proof of Theorem~\ref{thm:ten}]
We now need only that the centred triangle $z_0z_1z_2$ be nondegenerate.
We will add the same point $s$ to both lists, choosing it in the plane
of the midpoints so that all new distances agree. We want $s$ to see just one exceptional facet
in each polytope. This calls for one negative barycentric coordinate
in the triangle of midpoints. Take
\begin{equation}\label{eq:s}
 s=c_0-\tfrac12 c_1,\qquad 12s=7(a_0+b_0)-2(a_1+b_1)+(a_2+b_2).
\end{equation}
To obtain the second identity, add $2(c_0+c_1+c_2)=0$ to $12c_0-6c_1$
and substitute $2c_i=a_i+b_i$. The coefficients now sum to $12$, so
we can apply the identity to affine functions.

For our numerical example $s=(0,0,0,1,-1)$. The radii agree by
Section~\ref{sec:nine}. The displacements are perpendicular to the plane,
so the inner products with $s$ also agree. Hence each old vertex has the
same distance to $s$ in both lists. The new hulls $P^+$ and $Q^+$ still
contain the origin in their interiors.

\head{Visible facets}\label{par:extend}
A facet with defining function $f\ge0$ on the old polytope is visible
from $s$ if $f(s)<0$. By \eqref{eq:s},
\[
 12f(s)=7(A_0+B_0)-2(A_1+B_1)+A_2+B_2.
\]
We can read the sign from the support in Lemma~\ref{lem:facets}.
On a path with $k=0$ or $1$, the ratio
$A_i/B_{i+k+1}=(\beta/\alpha)\lambda^k$ lies strictly between
$1/2$ and $2$. Hence the endpoint with the smaller index in the order
$0<1<2$ contributes more to $12f(s)$ in absolute value. For $k=2$ both
endpoints have the same index. For example, the bold path $a_1m_2b_0$ in
Figure~\ref{fig:crossings} gives $7B_0-2A_1>0$, whereas
$a_1m_2m_0b_1$ gives $-2(A_1+B_1)<0$.

On each of the three exceptional supports only the point outside $M$
contributes. The sign of $1-\lambda^3$ decided whether this was a $b$
or an $a$. Of these three points, only the one with index one has
negative coefficient in \eqref{eq:s}. No facet hyperplane contains $s$.

The four visible facets have the following complements. Only the last one changes.
\begin{equation}\label{eq:forms}
 \{a_1,b_2\},\quad \{a_2,m_0,b_1\},\quad \{a_1,m_2,m_0,b_1\},\quad
 \begin{cases}
  M\cup\{b_1\}&\text{in }P,\\
  M\cup\{a_1\}&\text{in }Q.
 \end{cases}
\end{equation}

\newpage
\head{Extending the graph}
The three paths $a_0b_1$, $a_1m_2b_0$ and $a_2m_0m_1b_2$ are pairwise
disjoint and their functions are positive at $s$. The corresponding
facets remain facets. Each old vertex or edge avoids at least one of
the paths and thus belongs to a surviving facet. The six diagonals are still
excluded by the crossings.

For an old vertex or edge $F$, we claim that $\operatorname{conv}(F\cup\{s\})$
is a face of the new hull exactly when $F$ lies in a visible facet.
Indeed, $F$ survives, so an affine function exposing it in the new hull
is positive at $s$. If a visible facet contains $F$, add a positive
multiple of its defining function until the value at $s$ is zero.
The old zeros are unchanged, as required.

Conversely, suppose no visible facet contains $F$. Since $s$ lies on
no facet hyperplane, every facet inequality tight on $F$ holds strictly
at $s$. Move a short way from a point in the relative interior of $F$
towards $s$. The tight inequalities become strict and the others
remain strict by continuity.
The segment thus enters the interior and cannot lie in a proper face.

The first two sets in \eqref{eq:forms} are disjoint, so every old
vertex belongs to a visible facet. Hence $s$ is joined to all nine
vertices, giving $30+9=39$ edges. Each old vertex still has a
non-neighbour, so $s$ is the unique vertex adjacent to all others.

\head{Missing triangles through $s$}\label{par:missing}
Call a triangle of the graph \emph{missing} if its vertices do not span
a face. Mark an old edge $vw$ whenever $svw$ is missing. By the claim,
$vw$ is marked exactly when it meets all four sets in \eqref{eq:forms}.

The first two sets force one endpoint in $\{a_1,b_2\}$ and the other
in $\{a_2,m_0,b_1\}$. All six pairs are edges. The third set rules out
$b_2a_2$. The last rules out $a_1a_2$ in $P^+$ and $b_1b_2$ in $Q^+$.

\begin{figure}[h]
  \centering
\begin{tikzpicture}[x=1.65cm,y=1.65cm,line cap=round,line join=round,
                    every node/.style={inner sep=3pt}]
  \foreach \side/\name in {0/P,1/Q}{
    \begin{scope}[xshift=\side*6.3cm]
      \node at (-.93,.5) {$\name^+$};
      \draw[ink,line width=1.2pt] (0,1)--(1,1)--(1,0)--(0,0);
      \ifnum\side=0
        \draw[rust,line width=2.1pt] (0,1)--(0,0);
      \else
        \draw[rust,line width=2.1pt] (1,1)--(2,1);
        \fill (2,1) circle (2.4pt) node[above] {$a_2$};
      \fi
      \foreach \x/\y/\v/\pos in {0/1/b_1/above,1/1/a_1/above,1/0/m_0/below,0/0/b_2/below}
        \fill (\x,\y) circle (2.4pt) node[\pos] {$\v$};
    \end{scope}
  }
\end{tikzpicture}
\space
  \caption{The four missing triangles through $s$, drawn as their edges
    opposite $s$. Three edges are common to both graphs.
    The fourth closes a cycle in $P^+$ and branches
    off at $a_1$ in $Q^+$. Isolated vertices are omitted.}
  \label{fig:missing}
\end{figure}

A face-lattice isomorphism must fix $s$ and carry marked edges to
marked edges. Ignoring isolated vertices, we have a cycle in $P^+$
and a tree with three edges meeting at $a_1$ in $Q^+$.
Hence the face lattices are not isomorphic.
\end{proof}

\section{Remarks and extensions}

\head{Inequalities}\label{rem:inequalities}
Fix an isomorphism between the edge graphs of two polytopes $P'$ and $Q'$
with $0\in\operatorname{int}Q'$. Winter's Conjecture~1.2 \cite{W} asserts
that an orthogonal transformation takes $P'$ to $Q'$ if each edge of
$Q'$ is no longer than its counterpart in $P'$ and each radius is no smaller.
Theorem~\ref{thm:nine} disproves this even with equality throughout.

Conjecture~5.1 of \cite{W}, whose idea Winter attributes to Joseph
Doolittle, allows the edge graph of $P'\subset\R^d$ to be embedded
in $\R^e$ under the same inequalities. It predicts that the embedding $q$ is
isometric to the original one provided the origin is interior to
each of the translated cones
\[
  q_i+\operatorname{cone}\{q_j-q_i:ij\in E\},
\]
where $E$ is the edge set. In Theorem~\ref{thm:nine} let $q$ map each
vertex of $P$ to its counterpart in $Q$. Cutting off a vertex of $Q$
by a nearby hyperplane shows that the incident edges generate its
tangent cone. Each translated cone thus contains $Q$, hence a
neighbourhood of the origin. Yet an isometry of the vertex sets would
extend to their convex hulls, contradicting Theorem~\ref{thm:nine}.

\newpage
\head{Finitely many realizations}\label{rem:finite}
Fix the graph, edge lengths and radii, with the origin interior.
Only finitely many polytopes realize these data up to orthogonal
transformations. This is immediate for a point or a segment.
In higher dimensions, label the vertices by the given graph.
There are only finitely many labelled face lattices, since each face
is determined by its vertices. Each lattice fixes the dimension and
gives at most one realization up to orthogonal transformations
\cite[\S1.1, Theorem~4.7 and Corollary~4.10]{W}.
This argument covers only the interior case of Winter's
Question~5.12 \cite[\S5.8]{W}, which also allows the origin to lie
on the boundary or outside.

\head{Higher dimensions}\label{rem:pyramids}
In every dimension above five, iterated pyramids disprove
Conjecture~1.1 and answer Question~5.7 in the negative.
At each step place the
current polytope at height $-1$ and add the apex $(0,1)$, increasing
both the dimension and the number of vertices by one. At height
$-1<t<1$ the section is a copy of the old polytope scaled by $(1-t)/2$,
so the origin remains interior. The base keeps all its edges and
the apex is joined to every base vertex. A vertex of radius $r$ now
has radius $\sqrt{r^2+1}$ and distance $\sqrt{r^2+4}$ to the apex,
so corresponding measurements still agree.

How can we recognize the original base if the labels are forgotten?
Consider the facets that omit exactly one vertex. None of our four
initial polytopes has such a facet. Indeed, the omitted vertex would
be a pyramid apex, adjacent to every other vertex. Neither $P$ nor $Q$
has a universal vertex. In the ten-vertex polytopes only $s$ is
universal, and the other nine vertices already span the ambient space.

Each pyramid contributes one new facet of this kind, its base.
Every lateral facet is a pyramid over an old facet and omits exactly
the vertices that the old facet omitted. Thus after any positive
number of steps the vertices omitted by these facets are precisely
the successive apices. Intersecting the facets recovers the original
base. An isometry between the pyramids is affine by midpoint preservation
and continuity, so it preserves facets. Hence an isometry in the first
example or a face-lattice isomorphism in the second would restrict to
one on the original bases.

\section*{Statement on AI use and verification}\label{sec:verification}
\begingroup\small

Fabien Stepho directed the investigation and coordinated the reviews.
AI agents using GPT-6.3 Astra Max (OpenAI) and Claude Opus 5.6 (Anthropic)
developed the examples and proofs,
wrote the paper and produced the figures and code. AI agents reviewed
the arguments and references, compared the formal statements with the
paper and ran the checks. The author personally reran the Lean
verification. No human verification of the written proofs or of
their translation into Lean is claimed.

For the explicit integer coordinates, Lean~4 with Mathlib proves
Theorems~\ref{thm:nine} and~\ref{thm:ten}, Lemma~\ref{lem:facets} and
the two lists in Figure~\ref{fig:missing}. For instance, Lean rules out
an isometry by comparing sums of squared distances from individual
vertices. The derivation of
the coordinates, the geometric visibility argument, the general family
of auxiliary triangles and the three remarks remain on paper.
The Lean kernel and con-ron checked the same proof export. For the
corresponding Lean declarations, see the
\href{https://github.com/fstepho/polytope-reconstruction-lean/blob/v1.0.0/PROOFS.md\#proof-map}{proof~map}
in \texttt{PolytopeReconstruction}~v1.0.0.

\endgroup
\end{document}